\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{anysize}
\usepackage{color,mathrsfs,txfonts,latexsym,indentfirst,microtype}
\usepackage{needspace}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
linktoc=all,
pdftitle={Sharp multiplier bounds for discrete Euclidean balls},
pdfauthor={Ziming Wang},
pdfsubject={Sharp multiplier bounds for discrete Euclidean balls},
pdfkeywords={Lattice ball, Fourier multiplier, adjacent radii, parity, discrete Gaussian}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\hh}{\boldsymbol\pi}

\begin{document}
\title{\bfseries\Large Sharp multiplier bounds for discrete Euclidean balls%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}.
Primary 42B15. Secondary 11P21, 42B25.\endgraf
\textit{Key words and phrases.}\ Lattice ball, Fourier
multiplier, adjacent radii, parity, discrete Gaussian.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
{\small\textbf{Abstract}\quad
Let $m_N$ be the Fourier multiplier of normalized averaging over
the integer points of a Euclidean ball of radius $N$ in dimension $d$.
We determine the orders of both multiplier constants in the decay and
difference estimates proposed by Bourgain, Mirek, Stein and Wr\'obel.
The supremum of $(N/\sqrt d)|\xi||m_N(\xi)|$ and that of
$N|m_{N+1}(\xi)-m_N(\xi)|$ are each comparable to
$1+\min(N,d/N)$. In particular both estimates hold uniformly for
$N\ge ad$ for each fixed $a>0$, and the linear threshold is sharp.
We also compute the leading constants when $N/\sqrt d$ tends to
infinity and $N/d$ tends to zero. The proof uses a centered Gaussian
coefficient integral, cancellation of the first order term at zero,
and a sixth moment estimate away from the two principal arcs.
}
\end{minipage}
\end{center}

\begingroup
\setlength{\baselineskip}{15pt}
\tableofcontents
\endgroup

\Needspace{14\baselineskip}
\section{Introduction}

\subsection{Background and motivation}
For positive integers $d,N$ let
$$
 B_N=\{x\in\Z^d: |x|^2\le N^2\},\quad
 m_N(\xi)=\frac{1}{\#B_N}\sum_{x\in B_N}e^{2\pi i x\cdot \xi},
 \quad \kappa=\frac N{\sqrt d}.
$$
Here $|\cdot|$ is the Euclidean norm and $\xi$ is represented in
$[-1/2,1/2)^d$. In their survey \cite[pp.~129--131, (49)]{BMSW},
Bourgain, Mirek, Stein and Wr\'obel asked whether, for Euclidean
balls, one has
\begin{equation}\label{eq:question}
 |m_N(\xi)-1|\le C\kappa|\xi|,\quad
 \kappa|\xi|\,|m_N(\xi)|\le C,\quad
 N|m_{N+1}(\xi)-m_N(\xi)|\le C
\end{equation}
with one absolute constant. This is the case $q=2$ of their question
on $\ell^q$ balls. In the preprint version the display is numbered (3.5).
Let $A_{d,N}$ and $D_{d,N}$ denote the suprema over $\xi$ of the second
and third left sides, respectively.

\subsection{Main results}
The first estimate in \eqref{eq:question} follows from
\begin{equation}\label{eq:first}
         |m_N(\xi)-1|\le\min(2,2\pi^2\kappa^2|\xi|^2).
\end{equation}
In fact the coordinate signs give zero mixed moments and the coordinate
permutations give second moments at most $N^2/d$. Apply
$1-\cos u\le u^2/2$.

\begin{theorem}\label{th:main}
For all $d,N\ge1$,
\begin{equation}\label{eq:main}
 A_{d,N}\sim 1+\min(N,d/N),\quad
 D_{d,N}\sim 1+\min(N,d/N).
\end{equation}
\end{theorem}

Thus \eqref{eq:question} holds uniformly throughout $N\ge ad$ with
constants depending only on $a>0$. Conversely, if a positive
threshold $L(d)$ satisfies $L(d)/d\to0$ along a subsequence with
$d\to\infty$, both constants are unbounded on $N\ge L(d)$.
Take $N=\max(\lceil L(d)\rceil,\lceil\sqrt d\rceil)$.

\begin{theorem}\label{th:leading}
If $N/\sqrt d\to\infty$ and $N/d\to0$, then
$$
          \frac{N}{d} A_{d,N}\longrightarrow\frac18,\quad
          \frac{N}{d} D_{d,N}\longrightarrow\frac12 .
$$
\end{theorem}

\subsubsection*{Previous work}
The Euclidean estimates in \cite{balls} were developed for dyadic
maximal functions. Full maximal estimates have since been obtained
by Jin and Su \cite{JS}, Mao \cite{Mao}, and Hormozi, Niksi\'nski
and Wr\'obel \cite{HNW}. Their arguments use approximations by
normalized discrete Gaussians, including modulated terms. The
two-product approximation used in Section~5 overlaps with
\cite[Proposition~4.2, Lemma~4.10 and Theorem~5.1]{JS}.
For fixed $a,A>0$ they obtain an $O_{a,A}(d^{-1})$ absolute error
when $ad\le N^2\le Ad^2$, using the actual parity value as a
coefficient. Their formulas (115)--(116) also describe the leading
central contributions in the growing range. Here we keep a relative
error at the parity frequency without an upper cutoff on $N$,
and determine the two suprema in \eqref{eq:question}. The
distinction between consecutive squared radii and consecutive radii
is important here. Increasing $N$ by one changes the squared radius
by $2N+1$. The result on differences for cubes in \cite{cube}
concerns another family of averages.

The parity frequency $\xi_*=(-1/2,\ldots,-1/2)$ already appears in
\cite[Remark~6]{HNW}. The public problem sheet \cite{sheet} records
the failure of uniform bounds at small radii and asks about $N\ge Cd$.
We include the short small-radius argument for completeness. The new
estimates below quantify the obstruction at every scale and explain
its transition to the $1/N$ difference bound.

\subsection{Organization}
We compare both radii at the same Gaussian parameter. Near zero, a
bound by absolute values before taking real parts would lose a
factor of order $\sqrt d$ in the term linear in the change of squared
radius. Centering the energy removes that loss. Near the opposite
point of the circle the geometric denominator has no singularity.
Its contribution is at most of order $d/N^2$ for $\kappa\ge1/5$.
At $\xi_*$ it has this order for large $d$ and changes sign
at the next radius. The remaining arcs require estimates uniform
even for $N$ larger than every power of $d$. For these we combine
a strict gap in the one-coordinate characteristic function with a
sixth moment estimate.

\subsection{Notation}
We use $X\lesssim Y$ for $X\le CY$ with an absolute constant and
$X\sim Y$ for two-sided comparison. Subscripts indicate permitted
dependence.

\section{Reduction to Gaussian integrals}\label{sec:reduce}

\subsection{Small radii and bounded dimensions}
At $\xi_*$ the character is $(-1)^{|x|^2}$. Write $s_l$ for the number
of points with $|x|^2=l$. A point of energy $l-1$ has at least
$d-l+1$ zero coordinates. Choose one and replace it by either sign
of one. Each image has at most $l$ preimages with their choices,
whence
$$
            2(d-l+1)s_{l-1}\le l s_l .
$$
If $N\le\sqrt d/5$ and $d$ is large, the ratio $l/(2(d-l+1))$
is at most $1/8$ up to $l=(N+1)^2$. For $R=N,N+1$ the outermost
layer then accounts for at least $7/8$ of the ball. Thus
$(-1)^R m_R(\xi_*)\ge3/4$. Since $\kappa|\xi_*|=N/2$, the two
lower bounds follow in this range. The reverse bounds follow from
$|m_R|\le1$.

For any fixed bounded range of dimensions we give a separate
argument. We have $\#B_N\sim_d N^d$. Sum first over a coordinate
with $|\xi_j|=\max_i|\xi_i|$. A geometric sum on each fiber gives
$|m_N(\xi)|\lesssim_d (N|\xi_j|)^{-1}$ for $\xi\ne0$.
The shell $B_{N+1}\setminus B_N$ has cardinality comparable to
$N^{d-1}$ with constants depending on $d$. The upper bound follows
by covering its points with disjoint unit cubes inside a real annulus
of width $1+\sqrt d$ (use the entire outer ball for bounded $N$).
For the lower bound use all fibers indexed by $y\in\Z^{d-1}$,
$|y|\le N/2$. Their half-lengths increase by at least one, so each
gains at least two points. For $d=1$ use the single fiber.

This proves $D_{d,N}\lesssim_d1$ by subtraction of the averages.
For the reverse bound use
\begin{equation}\label{eq:test}
                  g_N(x)=\exp(-|x|^2/N^2).
\end{equation}
This is the characteristic function of a Gaussian of covariance
$2N^{-2}I$ evaluated at $x$, so the difference of its two averages
is bounded by $\sup_\xi|m_{N+1}-m_N|$. Indeed one can integrate the
multiplier difference against the Gaussian law after dividing its
variable by $2\pi$ and reducing modulo one. The newly added points
have values below $e^{-1}$. On the old ball the mean is at least
$e^{-1}+c_d$ by considering the ball of radius $N/2$.
The shell fraction is comparable to $1/N$. Finally,
\eqref{eq:first} at $\xi=e_1/(4\pi N)$ gives $A_{d,N}\gtrsim_d1$.
All these constants may be taken absolute over a fixed finite set of
dimensions.

\subsection{Centering at the smaller ball}
We can now assume $d$ sufficiently large and $\kappa\ge1/5$.
The estimates in this and the next section also hold with any
fixed positive lower bound for $\kappa$, allowing dependence on it.
Write
$$
 n=N^2,\quad h=2N+1,\quad \theta=2\pi\xi .
$$
We always reduce angular variables to $[-\pi,\pi)$, and write
$\hh=(\pi,\ldots,\pi)$ modulo $2\pi$. Choose $\lambda>0$ by
$$
 \mu(k)=Z^{-1}e^{-\lambda k^2},\quad Z=\sum_{k\in\Z}e^{-\lambda k^2},
 \quad b=\E_\mu k^2=n/d .
$$
The mean increases strictly from zero to infinity as $-\lambda$
increases from $-\infty$ to zero, since its derivative is
$\Var_\mu(k^2)>0$. With $r=\lambda^{-1/2}$ and $Y=\lambda(k^2-b)$
we have
\begin{equation}\label{eq:params}
 r\ge r_0>0,\quad r\sim \kappa,\quad Z\sim r,\quad
 \sigma_r^2=\E_\mu Y^2\sim 1 .
\end{equation}
Indeed, as $r\to\infty$, the law of $k/r$ converges in every moment
to the probability density $\pi^{-1/2}e^{-x^2}$, by Riemann sums
and Gaussian tail bounds. In particular $\lambda b\to1/2$. For bounded
$r\ge r_0$ use continuity and strict positivity. All fixed moments of
$|Y|$ and $|k|/r$ are bounded uniformly.

For a scalar angle $\alpha$ and a vector of angles $\theta$ define
$$
 f_\alpha(t)=\E_\mu e^{i(k\alpha+t(k^2-b))},\quad
 F_\theta(t)=\prod_{j=1}^d f_{\theta_j}(t),\quad q_0=e^{-\lambda}.
$$
Since $db=n$ is an integer, $F_\theta$ is $2\pi$-periodic and
\begin{equation}\label{eq:shift}
               F_\theta(\pi+t)=(-1)^n F_{\theta+\hh}(t).
\end{equation}
For $a\in\{0,h\}$ define
\begin{equation}\label{eq:J}
 J_a(\theta)=\int_{-\pi}^{\pi}
       \frac{F_\theta(t)e^{-iat}}{1-q_0 e^{it}}\,\frac{dt}{2\pi}
 =\frac{e^{-\lambda(n+a)}}{Z^d}\sum_{|x|^2\le n+a}e^{i\theta\cdot x}.
\end{equation}
The second identity follows by expanding the absolutely convergent
geometric series. Thus $m_N(\xi)=J_0(\theta)/J_0(0)$ and
$m_{N+1}(\xi)=J_h(\theta)/J_h(0)$. Both integrals use the parameter
of the smaller ball.

\section{One-coordinate estimates and the tails of the integral}\label{sec:arcs}

Fix $0<c_0<\min(1,\pi r_0/4)$ and then choose $0<\delta<c_0 r_0/2$
sufficiently small. At each of $0,\pi$ use a central arc of radius
$\delta\lambda$ and a transition region from $\delta\lambda$ to $c_0/r$.
Distances are taken modulo $2\pi$. We call the complement of the two
enlarged arcs the far region. At zero write
$$
 u=t/\lambda,\quad v_j=\min(1,r^2\theta_j^2),\quad
 V=\sum_j v_j,\quad M=\max(1,r\max_j|\theta_j|).
$$

\subsection{The central and transition regions}
For all real $u$ and $|\alpha|\le\pi$, summation by parts gives
\begin{equation}\label{eq:abel}
       |f_\alpha(\lambda u)|\lesssim\frac{1+|u|}{1+r|\alpha|}.
\end{equation}
Indeed $e^{-(1-iu)x^2}$ has total variation at most $C(1+|u|)$,
the partial sums of $e^{ik\alpha}$ are bounded by $C/|\alpha|$
for $\alpha\ne0$, and $Z\sim r$. Use also $|f_\alpha|\le1$.
For $v=\min(1,r^2\alpha^2)$ and $|u|\le\delta$,
\begin{equation}\label{eq:coordinate}
 |f_\alpha(\lambda u)|\le e^{-c(v+u^2)},\quad
 |\Im f_\alpha(\lambda u)|\lesssim v|u|+|u|^3 .
\end{equation}
Near the origin expand the characteristic function of $(k/r,Y)$
at $(r\alpha,u)$. Its covariance matrix is diagonal with both entries
bounded below, and the third moments are bounded. This proves the
first estimate for small $r|\alpha|+|u|$.
For large $r|\alpha|$ use \eqref{eq:abel}. At intermediate values
$\epsilon\le r|\alpha|\le C$ the modulus at $u=0$ is uniformly
less than one. For bounded $r$ this follows from compactness and
the full support of $\mu$. Along $r\to\infty$ take a subsequence
on which $r\alpha$ converges and use the continuous Gaussian limit.
A uniform bound for the $u$ derivative allows us to reduce $\delta$.
For the imaginary part expand $\E[\cos(k\alpha)\sin(uY)]$,
using $\E Y=0$ and $|1-\cos(k\alpha)|\lesssim v(1+k^2/r^2)$.

Reserving a largest coordinate in \eqref{eq:abel} and applying
\eqref{eq:coordinate} on the others gives
\begin{equation}\label{eq:central}
 |F_\theta(\lambda u)|\lesssim M^{-1}e^{-c(V+du^2)},\quad
 |\Im F_\theta(\lambda u)|\lesssim
       (V|u|+d|u|^3)e^{-c(V+du^2)}.
\end{equation}
For the second estimate telescope the difference with the conjugate
product, applying the imaginary part bound at the changed index.

For $\delta\le |u|\le c_0r$ we have, for each fixed $A>0$ and $d$
sufficiently large depending on $A$,
\begin{equation}\label{eq:trans}
 |F_\theta(\lambda u)|\lesssim_A M^{-1} e^{-cd}(1+|u|)^{-A}.
\end{equation}
Indeed, on $\delta\le|u|\le U$ with $U$ fixed we have a strict uniform
gap for each factor. First exclude $r|\alpha|$ large by \eqref{eq:abel}.
For bounded $r$, equality in the triangle inequality would require
$e^{i(k\alpha+tk^2)}$ to be constant on $\Z$. Taking $k=0,\pm1$
forces $t\in\pi\Z$, which is excluded. For unbounded $r$, take
convergent subsequences of $u,r\alpha$ and use the continuous Gaussian
law with a nonconstant quadratic phase. For larger $|u|$, Gaussian
Poisson summation gives
\begin{equation}\label{eq:gauss}
 |f_\alpha(\lambda u)|
 \le\frac{\sqrt\pi\,r}{Z}(1+u^2)^{-1/4}
 \sum_{m\in\Z}\exp\left(-\frac{r^2(\alpha-2\pi m)^2}{4(1+u^2)}\right).
\end{equation}
The sum is bounded for $|u|\le c_0r$. Choose $U$ large so that
the single-factor bound $C|u|^{-1/2}$ is at most $1/2$.
Use a fixed number of these factors for the prescribed power,
one factor for \eqref{eq:abel} and the rest for exponential decay.
This proves \eqref{eq:trans}. At $\pi$ we use \eqref{eq:shift}.

\subsection{A sixth moment and a gap on the far region}
\begin{lemma}\label{le:far}
Uniformly in $\alpha$ and $r\ge r_0$,
$$
 \int_{-\pi}^\pi |f_\alpha(t)|^6\,\frac{dt}{2\pi}\lesssim r^{-2},
 \quad \sup_{\dist(t,\pi\Z)\ge c_0/r}|f_\alpha(t)|\le 1-c .
$$
\end{lemma}
\begin{proof}
By orthogonality in $t$, the sixth moment is bounded by
$$
 Z^{-6}\sum_{\substack{x,y\in\Z^3\\|x|^2=|y|^2}}
                 e^{-(|x|^2+|y|^2)/r^2}.
$$
There are $O(R^4)$ such pairs with $|x|,|y|\le R$, $R\ge1$.
To see this, let $a=x-y$, $b'=x+y$. Then $a\cdot b'=0$,
and $a=0$ gives $O(R^3)$ choices. Otherwise write $a=g a'$ with
$g>0$ and $a'$ primitive. For $m=\max_i|a'_i|\le2R$ there are
$O(m^2)$ choices of $a'$ and $O(R/m)$ choices of $g$. Relabel so
that $|a'_1|=m$. The congruence
$a'_2 b'_2+a'_3 b'_3\equiv0\pmod m$ has exactly $m$ pairs of residue
classes by primitivity. Each pair gives at most $C(R/m)^2$ choices,
and $b'_1$ is then determined. Summing
$C m^2(R/m)(R^2/m)$ over $m$ gives the stated count.
Dyadic summation with the Gaussian weight proves the moment bound
for $r\ge1$, and smaller $r$ are immediate.

For bounded $r$ the gap follows by compactness as before. Otherwise,
suppose $r\to\infty$ along a sequence where the modulus approaches
one. The phases $a_k=e^{i(tk^2+k\alpha)}$ approach a common
unit complex number in mean square over $0\le k\le L=\lfloor r\rfloor$,
since each of these probabilities is at least $c/r$.
More precisely, taking the direction of the weighted mean gives
weighted mean square distance $2(1-|f_\alpha(t)|)$.
Thus the mean of $a_{k+1}\overline{a_k}$ for $0\le k<L$ tends to one.
Its modulus is $|\sin(Ls)|/(L\sin s)$ with $s=\dist(t,\pi\Z)$.
If $Ls\to\infty$ this tends to zero. Otherwise pass to a subsequence
with $Ls\to v\ge c_0$, giving $|\sin v|/v<1$. This is a contradiction.
\end{proof}

For later use we keep the full factor $\lambda$ even in the presence
of the denominator in \eqref{eq:J}. Let $\mathcal F$ denote the far
region and let $D=(\lambda^2+t^2)^{1/2}$. In \eqref{eq:gauss} the sum
is bounded by $C(1+rD)$ by comparison with an integral. Hence on
$\mathcal F$, where $c_0/r\le |t|\le\pi$ and $D\sim|t|$,
$$
          |f_\alpha(t)|\lesssim (r\sqrt D)^{-1}+\sqrt D
                                    \lesssim \sqrt{|t|}.
$$
Use two factors to absorb $|1-q_0e^{it}|^{-1}\lesssim1/|t|$,
six more in H\"older's inequality and the remaining factors for
exponential decay. Lemma~\ref{le:far} yields
\begin{equation}\label{eq:far}
 \int_{\mathcal F}|F_\theta(t)|\left(1+\frac1{|1-q_0e^{it}|}\right)\,dt
                         \lesssim\lambda e^{-cd}.
\end{equation}

\subsection{Local probabilities}
Let $S$ be the sum of the squares of $d$ independent variables of law
$\mu$. Define $p_j=\Prob(S=n+j)$ and $f(u)=f_0(\lambda u)$. Then
\begin{equation}\label{eq:local}
 p_j\lesssim\frac{\lambda}{\sqrt d},\quad
 p_j=\frac{\lambda}{\sqrt d}
       \left(\frac{1}{\sqrt{2\pi}\sigma_r}+o(1)\right)
       \quad\text{if } |j|\lambda\le A_0 ,
\end{equation}
where the upper bound holds for all integers $j$ and the error tends
to zero as $d\to\infty$ uniformly for each fixed $A_0$.
Indeed invert $F_0(t)e^{-ijt}$ by integration. The far and transition
regions give $O(\lambda e^{-cd})$ by \eqref{eq:far} and
\eqref{eq:trans}. The arc at $\pi$ has $V\gtrsim d$ after
\eqref{eq:shift}, so it satisfies the same bound.
On the arc at zero use $t=\lambda y/\sqrt d$. On bounded $y$ intervals,
$$
 f(y/\sqrt d)^d=
 \left(1-\frac{\sigma_r^2 y^2}{2d}+O(|y|^3d^{-3/2})\right)^d,\quad
 e^{-ijt}=1+O_{A_0}(|y|/\sqrt d).
$$
The tail is dominated by $Ce^{-cy^2}$ by \eqref{eq:central}.
This proves \eqref{eq:local} and also
\begin{equation}\label{eq:mass}
 C_d:=\int_{-\delta}^{\delta}f(u)^d\,\frac{du}{2\pi}\sim d^{-1/2},
 \quad J_0(0)=\sum_{l\ge0}e^{-\lambda l}p_{-l}\sim d^{-1/2}.
\end{equation}
For the last lower bound use $0\le l\le 1/\lambda$.
The sum of the weights there is comparable to $\lambda^{-1}$,
as $\lambda$ is bounded above.

\section{The uniform bounds and the parity obstruction}\label{sec:bounds}

\subsection{Upper bounds}
The change of variables $t=\lambda u$ gives the factor
$$
             G(u)=\frac{\lambda}{1-q_0 e^{i\lambda u}} .
$$
It satisfies $|G|\lesssim1$ and $|\Im G(u)|\lesssim |u|$ since
$1-q_0\sim\lambda$. We have $r|\theta|\le M\sqrt V$.
Hence \eqref{eq:central} bounds the contribution to $J_a$ from the
central arc at zero by $C/(\sqrt d(1+r|\theta|))$. The adjacent
transition region gives $Ce^{-cd}/M$ by \eqref{eq:trans}, which is
also sufficient since $V\le d$. On the two pieces around $\pi$ the
denominator has modulus at least one. These pieces contribute at most
$C\lambda/\sqrt d$ by \eqref{eq:shift}, \eqref{eq:central} and
\eqref{eq:trans}. By \eqref{eq:far} and \eqref{eq:mass},
\begin{equation}\label{eq:decay}
       |m_N(\xi)|\lesssim (1+r|\theta|)^{-1}+\lambda.
\end{equation}
Since $|\theta|\le\pi\sqrt d$ and $\lambda\sim d/N^2$, this gives
$A_{d,N}\lesssim 1+d/N$.

Next use the identity
$$
 (m_{N+1}-m_N)J_0(0)=
 J_h(\theta)-J_0(\theta)-m_{N+1}(J_h(0)-J_0(0)).
$$
It suffices to estimate the differences of the integrals, as
$|m_{N+1}|\le1$. We keep the absolute estimates on the far region
and both pieces around $\pi$. Write $\beta=h\lambda\sim d/N$.
On the transition region at zero use $|e^{-i\beta u}-1|\le\beta |u|$
and \eqref{eq:trans} with $A=3$, at a cost of $C\beta e^{-cd}$.
On the central arc at zero, \eqref{eq:central} gives
$$
 |\Im(G(u)F_\theta(\lambda u))|
       \lesssim (|u|+d|u|^3)e^{-c'du^2},
$$
since $Ve^{-cV}$ is bounded. The integrand at $-u$ is the conjugate
of the integrand at $u$ by symmetry in the coordinate signs.
Taking the real part, we bound this contribution by a constant times
$$
 \int_{\R}\left(\beta^2 u^2+\beta|u|(|u|+d|u|^3)\right)
                  e^{-c'du^2}\,du
       \lesssim (\beta+\beta^2)d^{-3/2}.
$$
Division by $J_0(0)$ now gives
\begin{equation}\label{eq:diff}
  |m_{N+1}(\xi)-m_N(\xi)|\lesssim
     \lambda+\frac{\beta+\beta^2}{d}\lesssim\frac1N+\frac d{N^2}.
\end{equation}
Together with the trivial bounds $A_{d,N}\le N/2$, $D_{d,N}\le 2N$,
this proves both upper bounds.

\subsection{A relative estimate at the parity frequency}
\begin{proposition}\label{pr:parity}
For each fixed $\kappa_0>0$, uniformly for $\kappa\ge\kappa_0$ as
$d\to\infty$,
\begin{equation}\label{eq:parity}
  (-1)^N m_N(\xi_*)=\tau_N(1+O_{\kappa_0}(d^{-1})),
  \quad \tau_N=\frac{1-q_0}{1+q_0}=\tanh(\lambda/2).
\end{equation}
\end{proposition}
\begin{proof}
On the central arcs the two normalized weights are
$$
               H_\pm(u)=\frac{1\pm q_0}{1\pm q_0e^{i\lambda u}} .
$$
Both have bounded first and second derivatives there, since
$\lambda/(1-q_0)$ is bounded and the plus denominator stays away
from zero. By conjugate symmetry,
$\Re H_\pm=1+O(u^2)$ and $\Im H_\pm=O(|u|)$.
Using \eqref{eq:central} at $\theta=0$ and taking real parts gives
\begin{equation}\label{eq:weight}
 \int_{-\delta}^{\delta} H_\pm(u) f(u)^d\,\frac{du}{2\pi}
   = C_d+O(d^{-3/2}).
\end{equation}
Indeed the error is controlled by the integral of
$C(u^2+du^4)e^{-cdu^2}$.

For $J_0(0)$ the main contribution comes from zero and has factor
$\lambda/(1-q_0)$ before the integral with $H_-$. The opposite arc
has $V\gtrsim d$ after the shift. All other terms are exponentially
small by \eqref{eq:trans} and \eqref{eq:far}. For $J_0(\hh)$ the main
contribution comes from $\pi$ and has factor $(-1)^n\lambda/(1+q_0)$
before the integral with $H_+$. Here it is important to have an error
of size $O(\lambda e^{-cd})$. This already holds on the far region
and the transition region at $\pi$. Near zero, take two coordinates
in \eqref{eq:abel} to gain $C(1+|u|)^2/r^2$. Apply
\eqref{eq:central} to the other $d-2$ coordinates on the central
arc, where their sum of $v_j$ is bounded below by $c(d-2)$.
On the transition region use \eqref{eq:trans} with $A=4$ for those
coordinates. Integration against $G$ gives the required error.
Since $n=N^2$ has the parity of $N$, \eqref{eq:mass} and
\eqref{eq:weight} give \eqref{eq:parity} by division.
\end{proof}

For $\sqrt d/5\le N\le d$ we have $\tau_N\sim\lambda\sim d/N^2$.
Use Proposition~\ref{pr:parity} at $N$ and $N+1$. The signs are
opposite and $\kappa|\xi_*|=N/2$, so both constants are at least
$c d/N$. This implies the desired lower bounds in this range.

\subsection{The lower bound for the difference at large radii}
For $N\ge d$ the lower bound on $A_{d,N}$ follows by taking
$\xi=e_1/(4\pi\kappa)$ in \eqref{eq:first}. Now $\lambda\lesssim d^{-1}$
and $h\lambda\lesssim1$. By \eqref{eq:local} and \eqref{eq:mass},
$$
   \frac{\#B_{N+1}-\#B_N}{\#B_N}
       =\frac{\sum_{j=1}^h e^{\lambda j}p_j}{J_0(0)}
       \sim h\lambda .
$$
The fraction of the new ball in the added shell is thus also
comparable to $h\lambda$. The sum of $e^{-\lambda l}p_{-l}$ over
$1\le \lambda l\le 2$ is comparable to $d^{-1/2}$. Indeed there are
order $\lambda^{-1}$ such integers and $n\lambda\sim d$.
A fixed positive fraction of the old ball therefore has
$|x|^2\le n-1/\lambda$. Its effect on the average of $g_N$ in
\eqref{eq:test} raises that average above $e^{-1}$ by at least
$c/(\lambda N^2)$. Every added point has value less than $e^{-1}$.
The difference of averages is at least $ch/N^2\gtrsim1/N$.
The Gaussian probability test of Section~\ref{sec:reduce} proves
the lower bound on $D_{d,N}$, completing Theorem~\ref{th:main}.

\section{Leading constants in the intermediate range}

\subsection{An absolute approximation}
Let $\Phi_N(\theta)=F_\theta(0)$ with $\lambda$ matched to $N$ as
above. Uniformly for $\kappa\ge1/5$,
\begin{equation}\label{eq:approx}
 m_N(\xi)=\Phi_N(\theta)+(-1)^N\tau_N\Phi_N(\theta+\hh)+O(d^{-1}).
\end{equation}
This first approximation by the two products is useful in a different
range from the relative estimate \eqref{eq:parity}. We give the proof
to specify the error required here.

On the arc at zero write
$$
 a_j=\E_\mu\cos(k\theta_j),\quad
 b_j=\E_\mu[(\cos(k\theta_j)-a_j)Y],\quad
 B=\sum_j b_j\prod_{l\ne j}a_l .
$$
Since $|\cos(k\theta_j)-a_j|\lesssim v_j(1+k^2/r^2)$, Taylor expansion
under the expectation gives
$$
 f_{\theta_j}(\lambda u)-a_j f(u)=i b_j u+O(v_j u^2),
 \quad |b_j|\lesssim v_j,\quad |B|\lesssim V e^{-cV}.
$$
Telescope the difference between the product of the original factors
and the product of $a_j f(u)$. In each summand use the expansion
at the differing factor. In its linear term replace all remaining
original factors by $a_l f(u)$ by a second telescoping sum. Terms
with two differences lose at most two factors in the exponential
estimate \eqref{eq:coordinate}, and their sum costs
$C u^2\sum_{j\ne l} v_j v_l$ times the remaining exponential.
Thus
\begin{equation}\label{eq:expand}
 F_\theta(\lambda u)=\Phi_N(\theta) f(u)^d+i u B f(u)^{d-1}
        +O\left(u^2(V+V^2)e^{-c(V+du^2)}\right).
\end{equation}
The same expansion holds for the shifted product. Integrate against
$H_-$ or $H_+$ on $[-\delta,\delta]$. Since $B$ is real and
$$
 |\Im(H_\pm f^{d-1})|\lesssim (|u|+d|u|^3)e^{-cdu^2},
$$
the integral of the linear term is $O(d^{-3/2})$ by conjugate symmetry.
The remainder has the same bound by absolute integration. Use
\eqref{eq:weight} for the first term. The transition and far regions
give exponentially small errors by \eqref{eq:trans} and \eqref{eq:far}.
After division by $J_0(0)=\lambda(C_d+O(d^{-3/2}))/(1-q_0)$,
we obtain \eqref{eq:approx}.

\subsection{Taking the two suprema}
By \eqref{eq:central} we have $\kappa|\xi|\,|\Phi_N(\theta)|\lesssim1$.
The shifted product has modulus at most one, while
$\sup_\xi\kappa|\xi|=N/2$. Use \eqref{eq:approx} for an upper bound
and evaluate at $\xi_*$ for the lower bound. Then
$$
          A_{d,N}=\frac N2\tau_N+O(1+N/d).
$$
For the other supremum we need to compare the unshifted products.
Allow the mean parameter $N$ to vary continuously for this calculation.
Differentiation of the Gaussian weights and the equation for $b$ gives
$$
  \frac{d a_j}{d\log\lambda}=-b_j,\quad
  \frac{d\log\lambda}{d\log N}=-\frac{2\lambda b}{\sigma_r^2}.
$$
The latter ratio is bounded, as is $B$. Therefore the supremum norm
of $\Phi_{N+1}-\Phi_N$ is $O(1/N)$. By \eqref{eq:approx} the two
shifted products contribute at most $\tau_N+\tau_{N+1}$ to the
difference, and this value is attained by their signed difference
at $\theta=\hh$. It follows that
$$
             D_{d,N}=N(\tau_N+\tau_{N+1})+O(1+N/d).
$$
Since $\lambda b\to1/2$ as $\kappa\to\infty$, both $\tau_N$ and
$\tau_{N+1}$ equal $(1+o(1))d/(4N^2)$ in the range of
Theorem~\ref{th:leading}. The error $O(1+N/d)$ is then $o(d/N)$.
This proves both limits. \hfill$\square$

\medskip
\noindent\textbf{Scope.} The bounds above concern Fourier multipliers
for solid Euclidean balls and their adjacent integer radii. They
give no corresponding difference estimate for spheres or for all
other $\ell^q$ balls.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}
\small

\bibitem{balls} J.~Bourgain, M.~Mirek, E.~M.~Stein and B.~Wr\'obel,
On discrete Hardy--Littlewood maximal functions over the balls in
$\Z^d$: dimension-free estimates, in \textit{Geometric Aspects of Functional Analysis},
Lecture Notes in Math. \textbf{2256}, Springer (2020), 127--169.

\vspace{-0.3cm}

\bibitem{BMSW} J.~Bourgain, M.~Mirek, E.~M.~Stein and B.~Wr\'obel,
On the Hardy--Littlewood maximal functions in high dimensions:
continuous and discrete perspective, in \textit{Geometric Aspects of Harmonic Analysis},
Springer INdAM Ser. \textbf{45}, Springer (2021), 107--148.

\vspace{-0.3cm}

\bibitem{HNW} M.~Hormozi, J.~Niksi\'nski and B.~Wr\'obel,
Dimension-free estimates for full discrete maximal functions associated
with Euclidean balls and spheres, arXiv:~2609.10763v1.

\vspace{-0.3cm}

\bibitem{sheet} P.~Ivanisvili (curator), Multiplier estimates for $q$-balls,
Problem P419 in \textit{Open problems from Jean Bourgain's papers},
6 December 2026, pp.~2--3,
\href{https://github.com/paatai/bourgain-problems/blob/8769f2da105912f082b8c2f320897a86ef81c0b0/problems/p419-multiplier-estimates-eq-q-balls/problem.pdf}{public problem sheet}.

\vspace{-0.3cm}

\bibitem{JS} K.~Jin and Q.~Su, Full-radius dimension-free maximal
inequalities for discrete Euclidean balls, arXiv:~2609.08433v3.

\vspace{-0.3cm}

\bibitem{Mao} S.-C.~Mao, Dimension-free estimates for the full discrete
Euclidean ball maximal function, arXiv:~2609.10083v2.

\vspace{-0.3cm}

\bibitem{cube} M.~Mirek, T.~Z.~Szarek and B.~Wr\'obel,
Dimension-free estimates for discrete maximal functions over cubes
in $\Z^d$, arXiv:~2609.24030v1.
\end{thebibliography}
\end{document}